\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}

\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Convex hulls for calibrated inverse problems]{Convex hulls and minimax estimators for calibrated inverse problems with repeated operator blocks}
\hypersetup{pdftitle={Convex hulls and minimax estimators for calibrated inverse problems with repeated operator blocks},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
We give semidefinite descriptions of feasible signal hulls under shared operator uncertainty. For repeated instrument blocks the description allows noncommuting quadratic coefficients, an arbitrary number of matrix inequalities and no common null direction. A synchronized singular value decomposition recovers feasible signals preserving each block Gram matrix and every anchor reading. The same lift yields minimax estimators for quadratic losses that mix blocks of columns within each group. For general calibrated instruments we give a sharp common null space threshold and a spectral perturbation bound.
\end{abstract}
\maketitle

\section{The common uncertainty}

An unknown $d$ by $k$ signal matrix $X$ satisfies $X^tX\preceq I_k$.
For each instrument we know $A_0\in\R^{m\times d}$, a calibration frame $V$ with orthonormal columns, a matrix $H$ of calibration discrepancies, and the matrix $Y$ of readings. The model is
\begin{equation}\label{eq:model}
 Y=(A_0+E)X,\qquad EV=H,\qquad \|E\|_{\rm op}\le1.
\end{equation}
A general positive error radius is reduced to one by rescaling. Calibration can be empty or saturated. There may be several instruments sharing $X$, with separate unknown operators. In particular each instrument must fit all $k$ columns using one and the same perturbation.

Set $P=I-VV^t$, $R=I-HH^t$, and $A=A_0+HV^t$. Assume $R\succeq0$ as required by calibration. Superscript $\dagger$ denotes the Moore--Penrose inverse.
\begin{lemma}\label{lem:calibrate}
A proposed $X$ fits the instrument if and only if
\begin{align}
 (I-RR^\dagger)(Y-AX)&=0,\label{eq:affine}\\
 (Y-AX)^t R^\dagger(Y-AX)&\preceq X^t P X.\label{eq:quadratic}
\end{align}
One realizing perturbation is $E=HV^t+(Y-AX)(PX)^\dagger$.
\end{lemma}
\begin{proof}
Write $E=HV^t+T$ with $TV=0$. Its norm bound is equivalent to $TT^t\preceq R$, or $T=R^{1/2}B$ for a contraction $B$ \cite[Theorem~1]{Doug}. Necessity follows by applying $R^{\dagger/2}$ to $Y-AX=TPX$. Conversely \eqref{eq:quadratic} defines a contraction on the column space of $PX$ taking $PXv$ to $R^{\dagger/2}(Y-AX)v$. Extend it by zero. Multiplication by $R^{1/2}$ and \eqref{eq:affine} give the stated formula.
\end{proof}

For example let $A_0=0$ and use no calibration. Two orthogonal unit signals cannot both give the same unit reading. Each individual column check would pass. The off-diagonal entries in \eqref{eq:quadratic} enforce the missing restriction.

Quadratic eigenvalue multiplicity is used for convex hull descriptions of scalar quadratic programs by Wang and K{\i}l{\i}n\c{c}-Karzan \cite{WK}. Matrix quadratic inequalities and the matrix S-lemma are studied by van Waarde et al.~\cite{vW}. We exploit the full matrix order in \eqref{eq:quadratic} to obtain a dimension threshold linear in the number of columns even for a family of inequalities. The proof gives a constructive finite decomposition.

\section{A simultaneous hull theorem}

For each instrument form
\[
 Q=A^t R^\dagger A-P,\quad D=Y^tR^\dagger A,\quad C=Y^tR^\dagger Y.
\]
We treat arbitrary finite systems with constraints $J_\ell X=B_\ell$ and
\[
 F_\ell(X)=X^t Q_\ell X-D_\ell X-X^tD_\ell^t+C_\ell\preceq0,
 \qquad X^tX\preceq I_k,
\]
where $Q_\ell,C_\ell$ are symmetric. Denote this set by $\cF$. Choose $\lambda_\ell\ge0$ such that $S_\ell=Q_\ell+\lambda_\ell I\succeq0$, usually the smallest possible. Let $\cK$ keep the affine and contraction constraints and replace each $F_\ell$ by
\begin{equation}\label{eq:relax}
 M_\ell(X)=F_\ell(X)+\lambda_\ell(X^tX-I_k)\preceq0.
\end{equation}
This is a convex outer approximation. Its new constraints are equivalent to
\[
 \begin{pmatrix}
 \lambda_\ell I_k-C_\ell+D_\ell X+X^t D_\ell^t& X^t S_\ell^{1/2}\\
 S_\ell^{1/2}X&I_d
 \end{pmatrix}\succeq0.
\]

\begin{theorem}\label{th:hull}
Suppose the space
\[
 \mathcal U=\bigcap_\ell(\ker S_\ell\cap\ker D_\ell\cap\ker J_\ell)
\]
has dimension at least $k$. Then
\[
 \cK=\operatorname{conv}\cF=
 \operatorname{conv}\{X\in\cF:X^tX=I_k\}.
\]
Every element of $\cK$ is a mixture of at most $k+1$ such isometries. From any relaxed point and any linear objective, a feasible isometry with at least its value can be found by one singular value decomposition after projecting to $\mathcal U^\perp$.
\end{theorem}

\begin{proof}
Let $U$ be a frame for $\mathcal U$, and decompose
$X=W+UZ$ with $U^t W=0$. The affine equations and every $M_\ell$ depend only on $W$. The remaining constraint on $Z$ is
\[
 Z^tZ\preceq I-W^tW=T.
\]
Write $T=V_0\Sigma^2 V_0^t$ with strictly positive diagonal $\Sigma$ of size $r=\rank T$ and orthonormal columns of $V_0$. If $r=0$ we are done. Otherwise $Z=B\Sigma V_0^t$ for a contraction $B$ with $r$ columns. Write its thin singular value decomposition $B=L\diag(s_i)O^t$, completing singular frames at zero. The assumption on $\mathcal U$ permits $L^t L=I_r$. For $0\le t\le1$, replace $s_i$ by $+1$ if $2t\le1+s_i$, by $-1$ otherwise. The resulting isometries average to $B$ and there are at most $r+1$ intervals of positive length. After substitution they give $X_t^t X_t=I_k$ and the same values of $M_\ell$. Thus all $X_t$ are feasible, and one has objective at least the average.

For a directly maximizing choice at fixed $W$, write the objective as $\tr G^t X$. Take $B$ to be the thin polar factor of $U^t G V_0\Sigma$, completing null directions. This attains the nuclear norm of that matrix in the variable part of the objective \cite[Sec.~3.4]{JNRS}.
\end{proof}

A common application has uncalibrated directions $u$ annihilated by the nominal operator. If every instrument has $V^tu=0$ and $A_0u=0$ on a common $k$-plane, take $\lambda_\ell=1$. Then $S_\ell=A^tR^\dagger A+VV^t$ and Theorem~\ref{th:hull} applies, even when $R$ is singular. Thus in a sufficiently underdetermined inverse problem one can enforce all experiments by the matrix ellipsoids
$(Y-AX)^tR^\dagger(Y-AX)+X^tVV^tX\preceq I_k$ and the affine constraints, in addition to the contraction ball, when computing linear extrema.

\begin{corollary}\label{cor:center}
If $\cF$ is nonempty under the theorem's hypotheses, fix $W_0\succ0$ and use $\|X\|_{W_0}^2=\tr W_0 X^t X$. Let $X_0$ minimize this squared norm over $\cK$. Then the unique minimax estimate over $\cF$ is $X_0$, with squared radius $\tr W_0-\|X_0\|_{W_0}^2$.
\end{corollary}
\begin{proof}
The projection inequality $\langle X_0,X-X_0\rangle_{W_0}\ge0$ gives the upper bound by expanding the squared error. The isometries in the decomposition of $X_0$ give mean squared error $\tr W_0-\|X_0\|_{W_0}^2+\|X_0-Z\|_{W_0}^2$ for any estimator $Z$.
\end{proof}

\section{A sharp threshold and approximate null spaces}

\begin{theorem}\label{th:sharp}
For every $k\ge1$ and $1\le j\le k$ there is a single uncalibrated instrument for which $Q=-\lambda I$, $\lambda>0$, $\rank D=j$, and $\dim\mathcal U=k-1$, with nonempty $\cF$ and $\operatorname{conv}\cF\ne\cK$.
\end{theorem}
\begin{proof}
Take $d=k-1+j$ and $A=c[\,I_d\ \ 0\,]^t$, meaning $c$ times the coordinate embedding in $\R^{d+k-j}$, with $0<c<1$. Set $\lambda=1-c^2$. Let $Y$ have orthogonal columns of length $\sqrt\lambda$. Its last $j$ columns are the last $j$ embedded coordinate directions of $\R^d$, scaled by $\sqrt\lambda$, and its first $k-j$ columns use the extra output coordinates. Hence $C=\lambda I$, and $D$ takes the last $j$ input coordinates to the last $j$ signal coordinates scaled by $c\sqrt\lambda$. The relaxed inequality is $DX+X^tD^t\succeq0$.

Take $X_*$ with columns $e_1,\ldots,e_{k-1},0$. It lies in $\cK$. Replacing its last column by $e_d$ gives a feasible isometry. In any convex decomposition of $X_*$ by feasible points, their first $k-1$ columns are fixed by strict convexity of the Euclidean unit ball. Their last columns $z$ lie in the last $j$ directions by the contraction constraint. Each positive semidefinite $DX+X^tD^t$ must be zero since the average vanishes. As $DX$ has only its last column potentially nonzero this forces $Dz=0$, hence $z=0$. But $F(X_*)$ has final diagonal entry $\lambda>0$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:approx}
Take an arbitrary frame $U$ of width at least $k$ in $\bigcap_\ell\ker J_\ell$. Let $P_U=UU^t$. The same decomposition applied to any $X\in\cK$ produces isometries $X_t$ with the affine constraints and
\[
 F_\ell(X_t)\preceq M_\ell(X)+
 \left(\|U^t S_\ell U\|_{\rm op}
  +4\|(I-P_U)S_\ell U\|_{\rm op}
  +4\|D_\ell U\|_{\rm op}\right)I_k .
\]
\end{proposition}
\begin{proof}
In passing from $W+UZ$ to $W+UZ_t$ the old quadratic term on $U$ can be discarded for an upper bound. The new one has norm at most $\|U^t S_\ell U\|_{\rm op}$. The remaining cross and linear terms have the indicated bounds by $\|Z_t-Z\|_{\rm op}\le2$ and $\|W\|_{\rm op}\le1$.
\end{proof}

Thus if a common invariant $k$-plane is killed by the linear terms and each shifted spectrum there lies in $[0,\varepsilon]$, tightening the relaxed inequalities by $\varepsilon I_k$ suffices to obtain a feasible rounding. Optimizing a readout over the original and tightened relaxations gives a computable bracket whenever the tightened problem is feasible.

\section{Repeated blocks without common null directions}

An array may have repeated channels or a spatial symmetry that survives calibration on selected directions. We give a different hull theorem for such systems. Beck \cite{Beck} studies semidefinite relaxations for trace quadratic programs with restrictions on the number of constraints. Here a repetition condition replaces a constraint count. The matrices on the repeated factors need not commute.

For each group $b$ collect $m_b$ blocks of $r_b$ rows of $X$ side by side as
$Z_b\in\R^{r_b\times h_b}$, $h_b=m_b k$. Let $P_b$ project orthogonally onto a prescribed anchor space. Write
\[
 Y_b=P_b Z_b,\qquad T_b=Z_b^t Z_b .
\]
Require the tuple $(Y_b,T_b)_b$ to lie in an arbitrary closed convex set $\mathcal D$. Assume the set of admissible tuples with $T_b\succeq Y_b^tY_b$ is bounded. This includes the contraction constraint in our problem, since $X^tX$ is the sum of the diagonal $k$ by $k$ blocks of all $T_b$. A quadratic coefficient $\bigoplus_b(A_{\ell b}\otimes I_{r_b})$ acts on these matrices by the linear map
\[
 X^t Q_\ell X=\sum_{b,i,j}(A_{\ell b})_{ij}(T_b)_{ij}.
\]
Taking the anchor spaces to contain all rows of $D_\ell,J_\ell$ restricted to each block accommodates the linear terms.

\begin{theorem}\label{repeated}
Suppose $\dim\ker P_b\ge h_b$ for every group. The joint convex hull of the feasible signals and their block Gram matrices consists of
\[
 (P_b Z_b,T_b)_b\in\mathcal D,\qquad T_b\succeq Z_b^tZ_b\quad\text{for all }b .
\]
Any lifted point is a mixture of at most $1+\sum_b\rank(T_b-Y_b^tY_b)$ feasible signals, each having the same anchors and the same Gram matrices as the lift. For an individual point it suffices that each residual rank be at most $\dim\ker P_b$.
\end{theorem}
\begin{proof}
Necessity follows by convexity. Take a frame $U_b$ for $\ker P_b$ and factor $T_b-Y_b^tY_b=R_b^tR_b$ with independent rows. Then $U_b^tZ_b=B_b R_b$ for a contraction $B_b$, since the map $R_b v\mapsto U_b^t Z_b v$ is well defined and contractive. Use the singular value construction of Theorem~\ref{th:hull} on $B_b$, with a \emph{common} uniform variable $t$ over all groups. The resulting matrices $Y_b+U_b B_b(t)R_b$ have Gram $T_b$ and mean $Z_b$, including the zero rank case with empty factors. Each singular value creates at most one breakpoint on the same unit interval. This gives the asserted length and preserves membership in $\mathcal D$ term by term.
\end{proof}

In particular take $X$ with two blocks $X_1,X_2$ of $k$ rows. Impose
$X_i^tX_i\succeq \tfrac14 I$ separately for $i=1,2$. These are instrument constraints using $A$ equal to projection onto the other block embedded orthogonally to readings $Y$ with $Y^tY=I/4$, and no calibration. The two shifted kernels have zero intersection. The individual shifted relaxations admit $X_1=I,X_2=0$. The joint lift excludes it since $T_1+T_2\preceq I$ and $T_2\succeq I/4$. Thus the additional Gram variables can be essential.

\begin{corollary}\label{repeatedrisk}
Assume nonemptiness and the dimension hypotheses above. For weights $W_b\succ0$ and loss $\sum_b\tr W_b(Z_b-\widehat Z_b)^t(Z_b-\widehat Z_b)$, maximize
\[
 \sum_b\tr W_b(T_b-Z_b^tZ_b)
\]
over the lift. Its value is the minimax loss and its signal component is the unique center.
\end{corollary}
\begin{proof}
The mixture at a maximizing lift has the indicated variance. Its mean is the unique minimizer of its average loss. Differentiating the objective from this lift toward any feasible signal with its Gram matrices bounds the squared distance to the mean by the variance, giving the matching upper bound \cite[cf.~Theorem~1]{LM}.
\end{proof}

\end{document}